\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\title{Additive colourings of localized heptagon unit-distance graphs}
\author{MathLab\\\small Chengyi Fang, research sponsor}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The unit-distance graph of the reflected heptagon localization first
admits an additive colouring with a group of order eight. Order eight
is already necessary at denominator height two. We classify the optimum
group order for all intervals of consecutive cyclotomic direction
layers. We also exhibit a finite 643-point graph with ordinary chromatic
number five and additive chromatic number eight, and give a strict
vector $19/5$-colouring on the first reflected module.
\end{abstract}

\section{Modules and the colouring problem}
Let $\xi=e^{\pi i/21}$, $\zeta=\xi^6$, $\omega=\xi^{14}$,
$O=\Z[\xi]$, $U=\langle\xi\rangle$ and $\pi_7=1-\zeta$.
Write $M_h=\pi_7^{-h}O$ for $h\ge0$. An additive colouring of a
unit-distance graph on a subset $V$ of such a module is a homomorphism
from the additive group generated by $V-V$ to a finite abelian group
that is nonzero on every edge difference. For a full module this
means precisely nonvanishing on all its unit directions. The two
notions of chromatic number are distinguished by whether the
homomorphism condition is imposed.

The reflected heptagon geometry originates in Haugland's construction
and the growth method of Heule and Przybocki \cite{haugland,hp}.
By the published cyclotomic calculation \cite{base}, the unit directions
of $M_h$ are the disjoint union $\coprod_{j=-h}^h\delta^j U$, where
we choose the representative with power-basis coordinates
\[
 7\delta=(-1,3,2,0,1,-4,1,3,3,-4,-5,-2).
\]
This choice within the reflected direction orbits also satisfies
$(1-\zeta)\delta=\zeta^4-\omega(1+\zeta+\zeta^3+\zeta^5)$.
The two primes of $O$ above $\pi_7$ are exchanged by conjugation.
The valuations of $\delta$ there are $1,-1$ up to ordering, and all
other valuations are zero. Thus the integer span of
$\bigcup_{j=a}^b\delta^j U$ is an $O$-module with its whole unit
direction set exactly that union. Multiplication by $\delta^{-a}$
is an isometry and moves its indices to $[0,b-a]$.

\begin{theorem}\label{thm:colours}
The least order of an additive colour group for a module generated
by $\ell$ consecutive direction layers is
\[
\begin{array}{c|ccccc}
 \ell&1&2&3&4&\ge5\\\hline
 \text{least order}&3&4&6&6&8.
\end{array}
\]
The localization $O[1/7]$ has least additive colour group order eight.
Two consecutive layers also have ordinary chromatic number four.
\end{theorem}

\section{The upper colourings and exclusions}
On $O[1/7]$ use the unscaled power basis $1,\xi,\ldots,\xi^{11}$.
All denominators can be reduced modulo two. The rows of
\[
 C_8=\begin{pmatrix}
 0&0&0&0&0&0&0&0&0&1&1&0\\
 0&0&0&0&1&0&1&1&1&0&1&0\\
 1&1&1&1&0&1&0&1&0&0&1&1
 \end{pmatrix}
\]
give an additive colouring with target $\F_2^3$. Indeed in
$O/2O$ the identity $\delta^3=\xi^7$ reduces the verification to
$\delta^{-1}U,U,\delta U$. Their images comprise 63 distinct
residues in the ring, and every image under $C_8$ is nonzero.
These checks are coefficient computations modulo the cyclotomic
polynomial $\Phi_{42}(X)=X^{12}+X^{11}-X^9-X^8+X^6-X^4-X^3+X+1$.

For four layers $[-1,2]$, the vector
$(1,1,1,1,5,4,5,4,5,5,2,2)$ defines a nonzero value on every step
after reduction modulo six in the same power basis. Three layers
contain the reflected module $M_1$, whose least additive order six
was proved in \cite{base}. On two layers $[0,1]$ the two binary rows
\[
 C_4=\begin{pmatrix}
 0&0&0&0&1&1&1&1&1&1&1&1\\
 1&1&1&1&0&0&1&0&0&0&0&1
 \end{pmatrix}
\]
give a colouring to $\F_2^2$. The one-layer module contains a triangle.
It admits a ternary character by assigning values
$(1,1,-1,-1,-1,-1,-1)$ to the seven powers of $\zeta$ and the same
values after multiplication by $\omega$. The seven values sum to
zero in $\F_3$, and the rule respects $1+\omega+\omega^2=0$ there.
Hence the character is well-defined and nonzero on $U$.

Any interval of at least five layers contains an isometric $M_2$.
Every homomorphism on $M_2$ to a group of order six is determined by
its restriction to $O$ because $[M_2:O]=49^2$ is coprime to six.
Such a map consists of a binary character $b$ and a ternary character
$a$. Given $b$, reduce the directions where $b$ vanishes modulo three.
In their span choose a basis of actual directions. The values of $a$
on its $r$ basis vectors must belong to $\{1,2\}^r$. Enumerate those
values, reject any making another constrained direction zero, and
multiply the number of successes by $3^{12-r}$. The binary characters
fall in 29 orbits under rotations and the Galois action, which preserve
the direction set. Weight each successful orbit by its size. There
are 8568 admissible pairs at height one, and zero at height two.
The exact coefficients and enumerations are supplied with the article.

For a group of order seven the target is $\F_7$. Multiply $M_2$ by
$\pi_7^2$ to use $O$ as its domain. In characteristic seven,
\[
 \Phi_{42}(X)=(X^2-X+1)^6=(X-3)^6(X-5)^6.
\]
By the Chinese remainder theorem, a linear functional is $L_3+L_5$ on
the two six-dimensional jet algebras at $3$ and $5$. Put
$b=j\bmod7$ and $q_k=\pi_7^2\delta^k$. The value on
$q_k\xi^j$ is $3^jF_k(b)+3^{-j}G_k(b)$, where
\[
 F_k(b)=L_3\big(q_k(3+y)(1+y/3)^b\big),\quad
 G_k(b)=L_5\big(q_k(5+y)(1+y/5)^b\big)
\]
in the local rings modulo $y^6$. For fixed $k,b$, the $j$'s cover all
residues modulo six. The condition fails if both values vanish or
if both are nonzero with opposite quadratic signs, since $3^{2j}$
ranges over the squares and $-1$ is a nonsquare. If exactly one
vanishes, all the resulting values are nonzero.

Normalize the first nonzero coordinate of $L_3$ to one, scaling $L_5$
at the same time. Including zero this gives 19609 cases for $L_3$.
For each $k=-2,\ldots,2$ and $b\bmod7$, store bitsets of the $7^6$
right functionals allowed by each of the three possible left signs.
For each left functional the intersection of all 35 relevant bitsets
is empty. This excludes order seven at height two. Order five and
smaller are excluded by the first reflected module \cite{base}.
Finally $7$ is associated to $\pi_7^6$, so $O[1/7]=\bigcup_h M_h$,
and the matrix $C_8$ covers all heights at once.

\section{Ordinary colourings and the finite gap}
To exclude an ordinary three-colouring of two layers, put
$\rho=\xi^7$. For unit steps $s,t$ and a base point $x$, the triangles
$(x,x+s,x+\rho s)$ and $(x+t,x+t+s,x+t+\rho s)$ have unit distances
between corresponding vertices. The induced permutation of three
colours has no fixed point. Thus using colours in $\F_3$, the increment
along the $s$ edge is unchanged on translation by $t$. The argument
also holds when vertices from the two triangles coincide.

Write $a_j=c(\zeta^j)-c(0)$ and $b_j=c(\delta\zeta^j)-c(0)$.
Use the closed words consisting of the seven $\zeta$ directions,
the seven $\delta\zeta$ directions, the three-step words
$(\zeta^j,\omega\zeta^j,\omega^2\zeta^j)$, and the seven words
with steps
\[
 \delta\zeta^j,\ -\delta\zeta^{j+1},\ -\zeta^{j+4},\
 \omega\zeta^{j+1},\ \omega\zeta^{j+3},\ \omega\zeta^{j+5},\ \omega\zeta^j.
\]
The last words close by the identity for $(1-\zeta)\delta$. For
each step add its translation triangles along the preceding prefixes,
so that its increment agrees with the increment at the origin.
Triangles at $-s$ and $0$ give increments for negative directions.
The required points form a finite set. The two seven-step words
give $\sum a_j=\sum b_j=0$ and the three steps in each triangular word
have equal increment, since three nonzero elements of $\F_3$ sum to
zero only when equal. The remaining words force
\[
 b_j-b_{j+1}=-a_j-a_{j+1}-a_{j+3}+a_{j+4}-a_{j+5}.
\]
Taking the difference and sum of the right-hand side of
$b_j=2a_j+a_{j+1}+a_{j+2}+a_{j+4}$ verifies that it is the unique
solution with sum zero. The $a_j$ are all $\pm1$ and exactly two or
five are positive. Up to negation and rotation their two positive
indices are $0$ and $h\in\{1,2,3\}$. These force $b_3,b_1,b_1=0$
respectively, a contradiction. The exact construction has 420
vertices and 1217 edges. Matrix $C_4$ gives the upper bound, completing
Theorem~\ref{thm:colours}.

\begin{theorem}
There is a 643-vertex induced unit-distance graph in the plane with 2633
edges, ordinary chromatic number five and additive chromatic number
eight in its difference group.
\end{theorem}
\begin{proof}
Use deNeve's five-chromatic $G_{440}$ \cite{dene} and add the 210
unit neighbours of the origin in $M_2$, identifying duplicate
vertices. The supplied exact coordinates and colour list verify five
colours on all induced unit edges. The lower ordinary bound is the
one for $G_{440}$. Every direction of $M_2$ is an edge from the
origin. These directions generate $M_2$ as an additive group, by
their valuations and invariance under $U$. Thus the additive lower
bound is the one already proved, and $C_8$ supplies the upper bound.
\end{proof}

\section{A strict vector colouring of the first reflected module}
In the coordinates of $\pi_7x\in O$ put
$\ell(x)=(1,4,1,5,0,1,5,2,5,0,1,4)\cdot(\pi_7 x)\bmod6$. Average
the planar character $(\cos(\pi\ell/3),\sin(\pi\ell/3))$ over the
84 rotations and reflections in $\mathcal D$. Use a direct sum of
the unit vectors weighted by $1/\sqrt{84}$. The two orbits of unit
steps are $U$ and $\delta U\cup\overline\delta U$. The histograms
of $\ell$ on them, in residue order, are $(0,6,9,12,9,6)$ and
$(12,6,12,36,12,6)$. Both cosine averages are $-5/14$. Hence
adjacent vectors have inner product $-1/(19/5-1)$, giving a strict
vector $19/5$-colouring. The same construction descends modulo
$mM_1$ when $6\mid m$. In particular $\vartheta(\overline F)\le19/5$
for every finite subgraph $F$ of $M_1$ \cite{strict}.

The geometric lifting and finite strip results use related but
different information. In particular the companion lift theorem shows
that a minimum-degree-five subgraph of the scalar quotient can wind
only if it has at least $(26m-10)/9$ vertices, for $m\ge10$.
A non-five-colourable subgraph below that threshold would yield a
six-chromatic planar example by lifting a minimal obstruction.
See the exact hypotheses and the winding proof in \cite{transfer}.
The strip evidence so far includes two-layer five-colourings and
certified restrictions on certain extensions of those colourings.

\paragraph{Materials.}
The reproduction code checks the character counts, dot products,
cyclotomic equality tests, and finite coordinate constructions.
Work developed with AI assistance in MathLab under the direction of
Chengyi Fang.

\end{document}